\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\C}{\mathbb C}

\newcommand{\Lef}{\mathbb L}
\newcommand{\bo}{\boxtimes}

\title{Zero-cycles on genus-one fibrations\\and the exterior square of a K3 surface}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Zero-cycles on genus-one fibrations and the exterior square of a K3 surface},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle

\begin{abstract}
We prove symmetry of the exterior product of two zero-cycles in the Albanese kernel of a smooth projective surface of geometric genus at most one admitting a genus-one fibration. In positive characteristic we give a slightly more general numerical criterion. The result holds integrally over algebraically closed fields in every characteristic. For an elliptic K3 surface the proof descends an Inose pencil to the unordered pairs of base points. The resulting fourfold is rationally connected. The change of sign of a relative differential recovers precisely the alternating projector on the two ordered fibres. For an elliptic base we instead fix the sum of the two points. The exterior square of the transcendental Chow motive splits, after one twist, through the middle motive of a single smooth projective surface. In particular, skew-adjoint endomorphisms of the transcendental motive are detected by cohomology. Over the algebraic closure of a finite field every curve on such a K3 is a constant-cycle curve. We also obtain a reduction for Tate classes attached to dependent Frobenius eigenvalues.
\end{abstract}

\section{Introduction}\label{intro}

For a smooth projective surface $S$ over an algebraically closed field $k$, write $A(S)$ for the kernel of the Albanese map on degree-zero zero-cycles modulo rational equivalence. We ask whether
\begin{equation}\label{sym}
                 a\times b=b\times a\quad\text{in }\CH_0(S^2)
                 \qquad(a,b\in A(S)).
\end{equation}
Here $\times$ is the exterior product, with both sides viewed on the same ordered square. For K3 surfaces this is Voisin's conjecture on zero-cycles \cite{voisin,bl}. For irregular surfaces we use the Albanese-kernel formulation of Laterveer \cite[Conjecture~1.2 and its footnote]{later}. Neither the individual points of a surface nor general degree-zero classes on an irregular surface are interchangeable in this assertion.

\begin{theorem}\label{main}
Let $S$ be a smooth projective surface over an algebraically closed field, admitting a genus-one fibration. Suppose the fibration is quasi-elliptic or
\[
                  \chi(\OO_S)+b_1(S)/2\le 2.
\] Then \eqref{sym} holds with integral coefficients. It also holds with rational coefficients after any field extension of the ground field.
\end{theorem}

We take the base of the fibration to be a smooth projective curve and the generic fibre to be regular and geometrically integral of arithmetic genus one. A section is unnecessary. Here $b_1$ is the first Betti number at any invertible coefficient prime. The inequality holds for $p_g\le1$ since $b_1\le2h^1(S,\OO_S)$, with equality in this last bound in characteristic zero. Over a nonclosed extension the rational Albanese kernel means the kernel after tensoring with $\Q$.

\begin{corollary}\label{k3}
Let $S$ be a projective K3 surface over an algebraically closed field whose N\'eron--Severi lattice contains a nonzero isotropic vector. In particular one may take any such surface of Picard number at least five. Then \eqref{sym} holds for all degree-zero classes, with the same conventions on fields and coefficients.
\end{corollary}

Indeed change sign, reflect in smooth rational curves to reach the nef cone, and take a primitive generator. The reflection procedure terminates since reflection in a curve with negative intersection decreases the positive degree against a fixed ample class. The primitive nef class of square zero gives a genus-one pencil. We use the K3 pencil criterion \cite[Chapters~8 and~11]{huy} and \cite[\S12.9, Proposition~12.8 and Corollary~12.9]{ss}, allowing the quasi-elliptic case in characteristics two and three. The rank assertion follows from Meyer's theorem for indefinite rational forms. The Albanese variety of a K3 surface vanishes.

For $p_g=0$ in characteristic zero the kernel itself vanishes by Bloch, Kas and Lieberman \cite{bkl} in the cases at issue here. For the proposed extension to all complex surfaces with $p_g=0$ see \cite[Corollary~1.2]{oabloch}. We need no general vanishing theorem for surfaces of general type.

For $p_g=1$, Voisin \cite{voisin} treated special examples. Bolognesi and Laterveer \cite[Theorem~5.3 and \S6]{bl} prove symmetry on families arising from order-three automorphisms. An Eisenstein case, including factorization of the exterior square, appears in \cite[\S10]{half}. For the Dwork quartics see Zheng \cite[Theorem~B]{zh}. For a rank-two exterior square over a cyclotomic coefficient field in special elliptic families see \cite[\S1, equation~(1)]{chord}. Laterveer \cite[Theorem~3.1]{later} proves the complex case with $p_g=1$ and $q=2$. Our geometric arguments concern the remaining two positive Euler characteristic cases for Jacobian fibrations. The first applies to the entire elliptic K3 locus. The second applies over an elliptic base and uses the group law on that base.

We use the classical pencil of Inose \cite{inose,ss}. For the ratio of ordinates on a product Kummer surface see Kuwata and Shioda \cite[\S2.2]{ku}. Kuwata gives the passage through the Jacobian to an Inose surface in \cite[\S4.4, equations (4.4.1)--(4.4.3)]{logan}, including a construction over the function field. Love \cite[Theorem~1.2 and \S3]{love} uses rational curves in this pencil for relations between products of rational points. OpenAI \cite[Theorem~1.3 and \S35.1]{oax} treats products of elliptic curves over $\Q$ and uses a different pencil in which Galois may exchange the two abscissae.

Here the parameters of the two fibres vary. We make the Inose equation symmetric in the inputs without exchanging any coordinates on the target. The resulting differential changes sign after pullback and exchange on the source. Section~\ref{pen} verifies the sign, the degree and the specialization to equal inputs. The degree-three hyperplane on the plane cubic suffices for descent. In Sections~\ref{rc} and~\ref{chow} we turn ramification on the base diagonal into a zero-cycle identity. The only finite-dimensionality used there is Kimura's theorem for products of curves. We pass to arbitrary characteristic in Section~\ref{pos}.

For the arithmetic application, write $T$ for the orthogonal complement of divisors in the untwisted second cohomology of a K3 surface. On a genus-one fibred K3 we obtain a splitting
\begin{equation}\label{source}
               (\bigwedge\nolimits^2 T)(1)
                \ \longrightarrow\ H^2(Z)
                \ \longrightarrow\ (\bigwedge\nolimits^2 T)(1)
\end{equation}
by cycles, with composite the identity and $Z$ a smooth projective connected surface. The splitting holds in rational Chow motives for all surfaces in Theorem~\ref{main}. The twist here and below is on the exterior power as a whole. Section~\ref{cut} proves the splitting. In Section~\ref{purity} we deduce that, over $\overline{\F_p(t)}$, the degree map on zero-cycles of a constant K3 with a genus-one pencil is an isomorphism. Section~\ref{arith} gives an application to the Tate conjecture. A word of length $k$ using $k$ distinct Frobenius labels on one fibred K3 surface costs only $\lceil k/2\rceil$ surface factors after this construction. The resulting surface may have large geometric genus. Algebraicity of the projected classes on its higher powers is a further question.

\section{A symmetric equation with an alternating differential}\label{pen}

Work first over a field of characteristic zero. For two elliptic curves with chosen short equations put
\[
 E_i:\quad y_i^2=x_i^3+a_ix_i+b_i,\qquad
 D_i=4a_i^3+27b_i^2\ne0,\qquad \omega_i=dx_i/y_i .
\]
Take the smooth minimal model $I_{12}$ of the elliptic pencil
\begin{equation}\label{inose}
 Y^2=X^3-3a_1a_2X+\frac{27}{2}b_1b_2
            -\frac14\left(R+\frac{D_1D_2}{R}\right).
\end{equation}
The right side is symmetric. Use the \emph{same} coordinates $R,X,Y$ for $I_{21}$.

\begin{lemma}\label{sympen}
The surface $I_{12}$ is a K3 surface with regular generator
$\Omega=(dR/R)\wedge(dX/Y)$. There is a rational map
$F_{12}:E_1\times E_2\dashrightarrow I_{12}$ of degree $36$ over the ground field with
\begin{equation}\label{diff}
                F_{12}^*\Omega=6\,\omega_1\wedge\omega_2 .
\end{equation}
After exchange of inputs the pullback along the swap is the negative of \eqref{diff}. The map specializes dominantly along the locus of equal smooth input curves, including constant special $j$-invariants.
\end{lemma}

\begin{proof}
At zero use $X_0=R^2X$, $Y_0=R^3Y$. The two short coefficients have orders at least four and exactly five. At infinity use $1/R$ in the same way. Elsewhere minimality holds also when $a_1a_2=0$, since the last coefficient has zeros of order at most two. These charts give fundamental line bundle $\OO_{\PP^1}(2)$, with fibres of type $\mathrm{II}^*$ at the two ends. The elliptic surface formulas \cite[\S\S4, 6 and 13.5]{ss} give trivial canonical bundle and zero irregularity. The form is $dR\wedge dX_0/Y_0$ at zero, with the analogous expression up to sign at infinity. It generates the holomorphic line.

Set $u=y_1/y_2$, $w=u^2$, $x=x_1$, $z=x_2$, $d=b_1-wb_2$. The fixed field of simultaneous inversion is the function field of the plane cubic over the $u$-line
\[
              x^3+a_1x+d=w(z^3+a_2z).
\]
It is smooth for transcendental $u$. An affine singularity would equate a critical value of the first cubic polynomial including $b_1$ to $w$ times such a value of the second. Those values are nonzero. The three points at infinity are simple. Differentiating gives
\[
 \omega_1\wedge\omega_2=2\,du\wedge\eta,\qquad
 \eta=\frac{dz}{3x^2+a_1}.
\]
The form $\eta$ on the plane cubic is its regular differential.

We check the Jacobian with its differential. Over a finite extension choose $r^3+a_1r+d=0$ and put $x=r+\lambda z$. Removing the known intersection gives
\[
   (\lambda^3-w)z^2+3r\lambda^2z+(3r^2+a_1)\lambda-wa_2=0.
\]
Write $V=2(\lambda^3-w)z+3r\lambda^2$. On the cubic,
\begin{align*}
 V^2=f(\lambda)&=(-3r^2-4a_1)\lambda^4+4wa_2\lambda^3+
                   4w(3r^2+a_1)\lambda-4w^2a_2,\\
 \eta&=-d\lambda/V .
\end{align*}
For the latter identity differentiate the residual quadratic with $w$ fixed. With ordinary descending coefficients $A,B,C,D,E$ of $f$, expansion gives
\begin{align*}
 I&=12AE-3BD+C^2=144w^2a_1a_2,\\
 J&=72ACE+9BCD-27AD^2-27B^2E-2C^3\\
  &=432w^2(D_1-54b_1b_2w+D_2w^2).
\end{align*}
Here $(3r^2+4a_1)(3r^2+a_1)^2=4a_1^3+27d^2$. Choose a simple root $\lambda_0$ and set $T_0=1/(\lambda-\lambda_0)$, $U=VT_0^2$ and $d_j=f^{(j)}(\lambda_0)/j!$. The cubic obtained by inversion is
$U^2=d_1T_0^3+d_2T_0^2+d_3T_0+d_4$. Its coordinates
\[
   \xi=d_1T_0+d_2/3,\qquad \upsilon=d_1U
\]
satisfy $\upsilon^2=\xi^3-(I/3)\xi-J/27$ and $d\xi/\upsilon=\eta$. The quartic is separable by the smooth genus-one birational model. Now
\[
                  X=\frac{\xi}{4w},\qquad
                  Y=\frac{\upsilon}{8u^3},\qquad R=D_2w
\]
give \eqref{inose}, with $dX/Y=2u\eta$ along the generic cubic.

Let $j$ be this isomorphism of smooth projective curves over the extension, and $H$ the hyperplane divisor at infinity on the plane cubic. In the elliptic group law take
\[
            P\longmapsto [3]j(P)-\sum_{Q\in H}j(Q).
\]
All conjugates of $j$ have the prescribed differential, so they differ from $j$ by translations. Indeed a pointed automorphism in characteristic zero is determined by its differential. Translations cancel in this formula. The map therefore descends, has degree nine and pulls the elliptic differential back to $6u\eta$. Wedging with $dR/R=2du/u$ gives \eqref{diff}. Simultaneous inversion and the map from $u$ to $R$ each contribute a factor two to the degree. Interchanging the two one-forms gives the asserted sign.

For specialization, even at equal inputs $w$ is transcendental and
$4a_1^3+27(b_1-wb_2)^2\ne0$. Thus one may choose $r$ \'etale locally at the generic point there. The quartic leading coefficient is nonzero, since its vanishing would force $4a_1^3+27d^2=0$ by the displayed identity for $d$. Its simple root may likewise be chosen \'etale locally. The invertible changes and the descended degree-nine map give the same construction on this fibre. In particular the generic image meets the smooth affine chart $RY\ne0$ over the parameter base and dominates the corresponding surface.
\end{proof}

\section{Rational connectedness over unordered pairs}\label{rc}

Let $f:J\to B$ be a relatively minimal Jacobian elliptic surface over $\C$ with positive $\chi=\chi(\OO_J)$, and write $E_t$ for a smooth fibre. Put $L=(R^1f_*\OO_J)^\vee$. We use
\[
          K_J=f^*(K_B+L),\qquad \deg L=\chi
\]
in additive notation \cite[Proposition~7.14]{kaw}. We consider the two cases
\[
 \begin{array}{ccl}
 g(B)&\chi&\text{ordered space } W\\
 \midrule
 0&2& J\times J\\
 1&1& W_s=\{(P,Q)\in J^2:f(P)+f(Q)=s\}.
 \end{array}
\]
In the second row fix an origin on $B$ and take a general $s\in B$. Then the finite singular set $\Sigma$ of $f$ and its image under $\iota(t)=s-t$ are disjoint. The four fixed points of $\iota$ are good parameters. Hence $W_s=J\times_B\iota^*J$ is smooth, since one projection to $B$ in the fibre product is smooth at each pair. The general fibre of $W_s\to B$ is geometrically integral and flatness excludes extra components.

Choose rational equations for $E_t$ that are short and smooth over a dense open of $B$. In the second row we require that the open contain all four fixed points, as it will for general $s$. In the first row the unordered base is $\Sym^2B=\PP^2$. In the second it is $B/\iota=\PP^1$. The symmetry of \eqref{inose} defines a family of surfaces over this unordered base. Compactify and resolve to a smooth projective model $Y$ mapping to that base. Keep the smooth affine chart $RY_{\rm aff}\ne0$ at good parameters, where $Y_{\rm aff}$ denotes the vertical coordinate in \eqref{inose}. The general fibres are smooth surfaces birational to the indicated K3 surfaces. Lemma~\ref{sympen} gives a dominant rational map
\[
                      F:W\dashrightarrow Y
\]
of degree $72$, of degree $36$ on either ordering of a general fibre.

\begin{proposition}\label{rcprop}
The variety $Y$ is rationally connected in both rows.
\end{proposition}

\begin{proof}
We first prove uniruledness. Resolve $F$ by $p:\widehat W\to W$, $q:\widehat W\to Y$. The ramification formula gives
\begin{equation}\label{ram}
             p_*q^*K_Y=K_W-p_*\mathcal R,\qquad\mathcal R\ge0.
\end{equation}
The strict transforms of the divisors over the branch of the ordered parameters lie in $\mathcal R$. Indeed by Lemma~\ref{sympen} their generic images lie on the chart smooth over the unordered base. The map of ordered to unordered parameters drops rank there. The differential on the total spaces must therefore drop rank as well.

In the first row $J$ is a K3 surface by the canonical formula and Leray, and $K_W=0$. There is a nonzero contribution over the diagonal of $B^2$. In the second row, writing $g:W_s\to B$, adjunction gives
\[
        K_{W_s}=g^*(K_B+L+\iota^*L).
\]
The bundle on the base has degree two, whereas the ramification contains four full fibres. In each case the right side of \eqref{ram} has negative intersection with the appropriate power of an ample class on $W$. Pullback by $q$ and pushforward by $p$ preserve pseudo-effectivity. Thus $K_Y$ is not pseudo-effective. The theorem of Boucksom, Demailly, P\u{a}un and Peternell \cite[Theorem~2.6]{bdpp} gives uniruledness.

Take a smooth projective base $Z$ of a maximal rationally connected quotient of $Y$. Suppose $d=\dim Z>0$. The base is not uniruled by \cite[Corollary~1.4]{ghs}, so $K_Z$ is pseudo-effective by the same theorem. Also $d<\dim Y$.

\paragraph{The fourfold.}
Compose with $F$ to get $h:J^2\dashrightarrow Z$. On a resolution of $h$ pull back $K_Z$ and push down to $J^2$. The resulting line bundle $M$ is pseudo-effective. The determinant of the differential on the regularity open extends to a nonzero map
\[
                        M\longrightarrow\Omega^d_{J^2},
\]
since its complement has codimension at least two. Its value is decomposable at a general point.

In the exterior decomposition for the two factors, no component involving $\Omega^1_J$ can be nonzero. Restrict to a general fibre for the factor on which this bundle occurs. The restricted line has nonnegative degree against an ample divisor, by approximating $M$ numerically by effective classes and intersecting with the moving ample curves on these fibres. A nonzero component would give a nonzero map to $\Omega^1_J$ on such a fibre. This contradicts slope stability of the K3 cotangent bundle of slope zero \cite[Chapter~9, Proposition~4.5 and Corollary~4.12]{huy}. Thus $d=2$. The image is in the two trivial summands. A nonzero map $M\to\OO$ forces $M$ trivial, since its zero divisor would otherwise have strictly positive ample degree and $M$ is pseudo-effective.

Write the resulting form as the sum of constant multiples of the two pulled-back holomorphic forms. Its square vanishes by decomposability, so just one multiple is nonzero. Its kernel is therefore the other tangent factor. In characteristic zero this implies that $h$ is constant on the corresponding general fibres and factors through a projection, say as $h_1\circ\operatorname{pr}_1$. One may obtain $h_1$ by restricting to a general constant section. For a general unordered pair $\{t,t'\}$, both ordered products $E_t\times E_{t'}$ and $E_{t'}\times E_t$ dominate the same surface in $Y$. Consequently the closures of $h_1(E_t)$ and $h_1(E_{t'})$ coincide. This would put the general image of $h_1$ in a single curve or point, contrary to dominance onto $Z$. The other projection gives the same contradiction.

\paragraph{The threefold.}
The map $Y\to\PP^1$ has a section. On the generic K3 surface one can take the zero section of its elliptic pencil at a general rational $R$, avoiding the indeterminacy of the chosen model by using the proper smooth model of the generic fibre. More explicitly, the birational map from the smooth minimal surface to any smooth projective model is defined off a finite set, so a rational point of the section away from this set suffices. Properness extends the resulting rational section over the base. Thus $Y$ is simply connected. On the smooth open of the base its fundamental group comes from the section by the homotopy sequence, since a blown-up K3 fibre is simply connected. This open part surjects on the fundamental group of $Y$, and the section extends over the simply connected line $\PP^1$.

A positive-genus curve cannot be the target of a dominant rational map from $Y$. For a surface target the general K3 fibre must dominate it. Indeed point images force factorization through the base. Curve images must be rational by pullback of one-forms to a resolved K3 fibre and would cover $Z$. Dominance on general fibres implies $q(Z)=0$ and $\kappa(Z)\le0$ by pullback of one-forms and pluricanonical forms. By the classification of complex surfaces the minimal model is a K3 or an Enriques surface. A map to the latter lifts to its K3 double cover by simple connectedness, also on the regularity open whose complement has codimension at least two. Thus in either case there is a map to a fixed K3 surface, dominant on general fibres.

Pulling back its two-form to $W_s$ gives a regular form restricting nontrivially to the general $E_t\times E_{\iota(t)}$. Its restrictions give a flat class on the smooth open, since a holomorphic form on a smooth projective variety is closed. They lie in the lines $H^{1,0}(E_t)\otimes H^{1,0}(E_{\iota(t)})$. A flat nonzero tensor of this kind forces each line to be constant in local flat coordinates, hence $j(E_t)$ to be constant. In this remaining case the singular set is nonempty since $\chi>0$. The isotrivial family has nontrivial finite local monodromy at a singular fibre by the Kodaira list, and this automorphism has no invariant vector on $H^1$. The second family is smooth there by disjointness. This precludes a nonzero flat class of the indicated kind and finishes the proof.
\end{proof}

\section{The alternating projector on the two orderings}\label{chow}

Use rational coefficients until the integral step. We treat the two cases of Section~\ref{rc} simultaneously. Write $O:B\to J$ for the section and $o_t=O(t)$. Put
\[
       D_J=\Delta_J-\Gamma_{O\circ f},\qquad
       \overline P=\tfrac12(1-\tau)\circ(D_J\bo D_J),
\]
where $\tau$ denotes exchange. The action of $D_J$ on zero-cycles subtracts the section lift of the degree on each fibre. It acts as the identity on the Albanese kernel, since the pushforward of that kernel to a curve is zero.

\begin{proposition}\label{project}
In either row of Section~\ref{rc}, $\overline P_*\CH_0(J^2)_{\Q}=0$.
\end{proposition}

\begin{proof}
Take a good general unordered pair $b=\{t,t'\}$ with $t\ne t'$. Put
\[
        A_b=(E_t\times E_{t'})\ \sqcup\ (E_{t'}\times E_t),
        \quad i:A_b\to J^2,\qquad j:Y_b\to Y.
\]
Write $C$ for the correspondence from $A_b$ to $Y_b$ given by the two graph closures and $D$ for its transpose. Use $\tau$ also for the swap from either component to the other.

On the direct sum of the two transcendental second cohomology groups,
\begin{equation}\label{norm}
                         DC=36(1-\tau).
\end{equation}
Here the equality refers to the action on cohomology. Indeed each surface has a one-dimensional holomorphic two-form space. Its transcendental part is a simple rational Hodge structure. In a decomposition by a polarization the complement of a summand containing the holomorphic line would be entirely of type $(1,1)$ and therefore algebraic. Both pullbacks preserve transcendental cohomology by adjunction, and are isomorphisms on these parts by \eqref{diff} and simplicity. Their transposes are $36$ times the inverse, as one sees by resolving each map and discarding algebraic exceptional classes. The two pullbacks agree up to minus the swap on the holomorphic line by \eqref{diff}. Their difference with this sign has a nonzero kernel, so they agree with this sign on the entire simple structure. This proves \eqref{norm} even for isogenous input curves.

We explain the Chow step on these particular fibres. On each ordered pair take the product of the two degree-one elliptic projectors defined with the origins. From this self-transpose projector remove its divisor part. Concretely, project representative divisors into the product projector, take a basis of their cohomology classes and use the inverse intersection matrix in the sum of exterior products of the divisors. The matrix is nonsingular by the Hodge index theorem, since the two discarded axis classes form a hyperbolic plane. The degree calculation for composition makes the divisor projector idempotent in Chow. It acts trivially on zero-cycles. Make the choices on the second component by exchange. Denote the resulting transcendental Chow projector on $A_b$ by $P$, and put $Q=P(1-\tau)/2$.

The motive $(A_b,Q)$ is a summand of a sum of products of curve motives. It is Kimura finite-dimensional. On this summand $QDCQ/72$ acts as the identity in cohomology, so its difference from the identity is nilpotent by \cite[Proposition~7.5]{kim}. Consequently
\begin{equation}\label{chowim}
      Q_*\CH_0(A_b)_{\Q}=(QDCQ)_*\CH_0(A_b)_{\Q}.
\end{equation}
This argument takes place separately on each good fibre. No uniform choice of the jumping divisor spaces is needed.

On zero-cycles $i_*Q_*=\overline P_*i_*$. Indeed the two elliptic projectors replace a point pair by the product of its two differences from the origins. If $\iota:W\to J^2$ denotes the inclusion, we also have
\[
              i_*D_*=\iota_*({}^t\Gamma_F)_*j_*.
\]
To check this last equality, choose $b$ in the open where $Y_b$ is smooth and the finite \'etale locus of the resolved graph meets $Y_b$ densely with all preimages on the two good ordered charts. Such an open exists by generic finiteness in characteristic zero, removing the image of the exceptional set. Move zero-cycles on $Y_b$ to this locus. Both sides are the sum of the point preimages. The cycle $C_*Q_*z$ has degree zero on $Y_b$ for every zero-cycle $z$ on $A_b$, since the projected classes have degree zero on each ordered component. Its image in $Y$ is zero by rational connectedness and Proposition~\ref{rcprop}. Applying $i_*$ to \eqref{chowim} gives $i_*Q_*=0$.

In the first row, point pairs on the chosen open generate the zero-cycles of $J^2$ by moving. In the second row first move in $J^2$ over the good values of the sum $s$. For each resulting $s$ move within the smooth $W_s$ to the good pairs of parameters for that $s$, and push the rational equivalence to $J^2$. This proves the asserted vanishing without uniformity of the resolutions in $s$.
\end{proof}

\begin{corollary}\label{fibrewise}
In both rows of Section~\ref{rc}, the products of any two classes of the form $[P]-[o_{f(P)}]$ are symmetric. The same is true over any algebraically closed field of characteristic zero.
\end{corollary}

\begin{proof}
Apply the proposition to a point pair. For the field assertion descend the surface, fibration and points to a finitely generated field, embed it in $\C$ and apply the complex result. A finite rational equivalence over $\C$ spreads over a variety of finite type over that field. Specializing on a suitable open at a closed point followed by norm gives the equality over the original field with rational coefficients. We will use this argument also for correspondences.
\end{proof}

\section{Jacobian reduction and arbitrary characteristic}\label{pos}

We now prove Theorem~\ref{main}. All the intermediate claims in this section use rational coefficients. We may contract exceptional curves in fibres. Indeed a blowup at a point preserves zero-cycles and the Albanese, and both blowup maps and their inverses on zero-cycles commute with exterior products. A quasi-elliptic fibration is dominated by a ruled surface after a finite extension of the base function field, since its geometric generic fibre is rational. Resolving this map and composing pullback and pushforward shows that its Albanese kernel vanishes. This argument allows inseparable degrees.

In the elliptic case let $f:J\to B$ be the relatively minimal Jacobian of the given fibration. By Kawabe \cite[Theorem~1.4 and Propositions~7.14, 7.19]{kaw}, the rational Chow motives of the two surfaces are isomorphic and
\[
       \chi(\OO_J)=\chi(\OO_S),\qquad
       b_1(J)=b_1(S).
\]
Degree-zero correspondences preserve Albanese kernels by functoriality of the Picard and Albanese varieties. The tensor square of a motivic isomorphism commutes with exchange. We can therefore prove the symmetry on $J$. Set $g=g(B)$. The section, the numerical hypothesis and the discriminant of the elliptic surface give
\[
                   0\le\chi\le 2-b_1(J)/2\le 2-g .
\]
Here $\chi=\deg L$ with $L=(R^1f_*\OO_J)^\vee$ as before. Equivalently one can use the Euler number formula including its wild terms \cite[\S6.7]{ss}.

\subsection{Positive Euler characteristic}

If $\chi=2$ then $g=0$. For $\chi=1$ we have $g=0$ or $1$. Over characteristic zero the two cases $g+\chi=2$ were proved in Corollary~\ref{fibrewise}. For $g=0,\chi=1$ the canonical formula and Leray give a rational surface by the classification of surfaces, so any two points are rationally equivalent. In all three cases symmetry holds for products of differences of points from the section on their respective fibres.

\begin{lemma}\label{lift}
The same assertion for differences on smooth fibres holds over any algebraically closed field of positive characteristic in these three cases.
\end{lemma}

\begin{proof}
We give a specialization argument allowing singularities on the closed Weierstrass model. Write $O$ also for the section divisor. The relatively minimal surface has a global generalized Weierstrass contraction
\begin{equation}\label{weier}
  J\longrightarrow W,\qquad
  y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6,\qquad
  a_i\in H^0(B,L^i).
\end{equation}
Here the equation denotes its ordinary projective cubic completion in the bundle with affine coordinates in $L^2,L^3$.

For details, put $V_n=f_*\OO_J(nO)$. The fibres have trivial dualizing sheaf and $h^0(\OO)=1$ by the canonical formula and the local freeness of $R^1f_*\OO_J$. This holds for the full scheme fibres. Duality gives $H^1(\OO(nO))=0$ on each fibre for $n>0$ since a constant vanishing at the section is zero. Consequently $V_1=\OO_B$, and adjunction gives exact sequences for $n\ge2$
\[
                0\to V_{n-1}\to V_n\to L^{-n}\to0 .
\]
They split successively since $H^1(B,L^j)=0$ for every $j>0$. Choose the lifts at $n=2,3$ with leading coefficient one. Their monomials $1,x,y,x^2,xy,x^3$ give the indicated graded basis through order six. Subtracting $x^3$ from $y^2$ gives \eqref{weier}. The system of order three is relatively generated, using the constant away from the section and the leading term of $y$ on it. Its map is birational onto the flat cubic model and contracts just the components disjoint from the section. The cubic fibres are integral, as may be seen from their unique smooth point at infinity with tangent line meeting the cubic to order three. Thus the surface is normal by the hypersurface criterion and smoothness at the generic point of each fibre. Contracted components are smooth rational curves by adjunction and the negative definiteness of the components off the section. The exceptional fibres are connected by normality.

On squares the proper pushforward $\CH_0(J^2)\to\CH_0(W^2)$ is an isomorphism. Indeed all points in a fibre are equivalent by rational chains. Every relation from a rational function on the normalization of a curve on $W^2$ lifts by lifting the two projections to $J$. For a projection constant at a singular point choose a fixed preimage. Otherwise lift on the general point and extend by properness. This proves injectivity as well as surjectivity.

Lift $B$ and $L$ to a complete mixed-characteristic discrete valuation ring with residue field $k$. One may use $\PP^1$ or a smooth lift of the elliptic curve with lifted points representing the line bundle. Vanishing of $H^1(B,L^i)$ for $i>0$ lifts all five coefficients. We can choose the lifts so that the generic family of plane cubics has smooth total space and only simple discriminant zeros. Indeed this is a nonempty open condition. In characteristic zero the short coefficients in $L^4,L^6$ separate first jets, so at any fixed point a repeated discriminant zero imposes at least two conditions, including on the locus where both coefficients vanish. Varying the point costs one parameter. The permitted lifts are Zariski dense, since they form a translate of a full submodule times the uniformizer in the free modules of sections. A simple discriminant zero gives a nodal fibre with smooth total space. The generic elliptic surface has the same base genus and fundamental degree.

Lift each chosen point of a smooth fibre by smoothness and lift its origin using the same base point. Specialize the characteristic-zero equality on the square to $W^2$, using specialization for flat families \cite[\S20.3]{fulton}. The equality over an algebraic closure of the generic field suffices by finite descent and norm. The isomorphism just proved returns the assertion on $J^2$.
\end{proof}

Every class of $A(J)$ is a sum of the differences in Lemma~\ref{lift}. Indeed move off singular fibres and subtract the section lift of the pushforward to $B$, which is zero in $\CH_0(B)$.

\subsection{Euler characteristic zero}

Here $g\le2$. All fibres of $f$ are smooth by the discriminant formula, and $j$ is constant by properness of $B$. After a connected finite \'etale Galois cover $D\to B$ the fibration with section becomes $D\times E$ for one elliptic curve $E$. To see this, the generic isomorphism torsor with $E$ is under the finite \'etale group of pointed automorphisms. At every point of $B$ it is unramified because good reduction gives trivial local inertia on prime-to-characteristic Tate modules, on which pointed automorphisms act faithfully. The isomorphism then extends by good reduction. Use the image group $G$ of this torsor. It acts freely on $D$ and faithfully on $E$.

If $E$ is supersingular in positive characteristic, products of two Albanese-kernel classes on $J$ even vanish rationally. Pull back to the product cover. On $D\times E$ the kernel is generated by products of degree-zero differences on the two curves, by subtracting the two axis projections. On $E^2$ all products of degree-zero differences vanish. Indeed $h^1(E)^{\otimes2}$ is a sum of four Lefschetz motives. The supersingular $j$-invariant lies in $\overline{\mathbf F}_p$, so $E$ has a finite-field model. After finite extension Frobenius is scalar on $H^1$ by supersingularity and semisimplicity. Tate \cite{tate} and the elliptic polarization then give the four divisor directions, which persist over the given field. The isomorphism in cohomology lifts to Chow by Kimura nilpotence \cite{kim}. This summand has zero Chow group of zero-cycles. Push down and divide by the covering degree on each factor.

In all other cases the product presentation lifts to characteristic zero if needed. The automorphisms of $E$ lift along with $E$. In characteristics two and three the ordinary case has only the sign group, and away from these characteristics one uses the constant special $j$ models for extra automorphisms. Lift $B$ and its finite \'etale cover to a complete discrete valuation ring. Smooth proper curves are unobstructed, and a finite \'etale cover lifts uniquely on nilpotent thickenings and algebraizes by proper existence. The deck action lifts with it \cite[Tag 0GS2]{stacks}. The free diagonal quotient is again a smooth projective surface over the ring.

If $G$ is trivial then $g\le1$ since $b_1(J)\le4$. For $g=0$ the kernel is zero. For $g=1$ it is generated by products of differences on the two elliptic curves. They lift to Albanese-kernel classes in characteristic zero, where symmetry is known by \cite[Theorem~3.1]{later}. Specialization gives the result. If $G$ is nontrivial, the generic characteristic-zero surface has irregularity $g$, since a nonidentity pointed automorphism has no invariant one-form. Necessarily $g\ge1$. At $g=1$ the cover is an elliptic curve acted on by translations. The average over $G$ kills the products of differences on $D\times E$, since translations act trivially on degree-zero classes of $D$ and $E/G$ is rational. Thus the kernel vanishes. At $g=2$ the irregularity is two and the geometric genus is one, so \cite[Theorem~3.1]{later} applies again. In both nontrivial cases the differences from the section on individual fibres belong to the characteristic-zero Albanese kernel, since their maps to the base vanish and the section splits an isogeny on Albanese varieties. To lift a special-fibre difference, lift the base point and then the chosen point on that fibre by smoothness, using the section over the lifted base point for the other term. These differences generate the required kernel on the special fibre as above. These arguments include characteristic zero directly.

\subsection{Coefficients}

For integral classes over an algebraically closed field the difference in \eqref{sym} is torsion by what we have proved. Its Albanese image on the square vanishes, as seen by projection to both factors. Rojtman's theorem \cite{roj} and its characteristic-primary part due to Milne \cite[Theorem~0.1]{milzero} give integral equality. After any field extension apply the result over its algebraic closure and use finite descent and norm for the rational equivalence. This proves Theorem~\ref{main}.

\section{The exterior square in Chow motives}\label{cut}

Use rational Chow motives, with $\Lef$ the Lefschetz motive, realized as $\Q(-1)$ in degree two. We recall the support argument in arbitrary characteristic. The passage from a generic point to support is the decomposition method of Bloch and Srinivas \cite{bs}. See also Kahn and Sujatha \cite[Lemma~2.3.6 and Theorem~2.4.1]{ksu}. For its application to Voisin's conjecture see Laterveer \cite[Corollary~2.7]{lat2}. The dimension bound for the intermediate motive also follows from the two-sided criterion of Vial \cite[Lemma~3.7 and Remark~3.9]{vial} by moving cycles away from $D_0$ in dimensions below $c$ and using duality. We give the correspondences to keep track of their supports. All varieties in this section are over an algebraically closed field. For $f:D\to V$ write $\Gamma_f$ for its graph as a correspondence from $D$ to $V$.

\begin{lemma}\label{cutlemma}
Let $P$ be a symmetric Chow idempotent on a smooth projective $n$-fold $V$, represented on $D_0\times V$ for some closed subset $D_0\subset V$ of codimension at least $c$, with $2c\le n$. Then $P$ has a representative supported on $D_0\times D_0$. Moreover $(V,P)$ is a direct summand of a finite sum of $h(Z_i)\otimes\Lef^c$ for smooth projective varieties of dimension $n-2c$.
\end{lemma}

\begin{proof}
If $A$ is the given representative, use $P={}^t A\circ A$. The refined pullback at the middle diagonal \cite[Chapter~6]{fulton} gives a representative with the asserted simultaneous support. For the splitting we use the opposite order.

By alterations \cite[Theorem~4.1]{dj} take a surjection $f:D\to D_0\subset V$ from a finite disjoint union of smooth projective $(n-c)$-folds. Pad smaller components by projective spaces. We may write
\[
          P=\Gamma\circ{}^t\Gamma_f,\qquad
          \Gamma\in\CH^{n-c}(D\times V)_\Q .
\]
Indeed each supporting cycle lifts with rational coefficients by taking a closed point over its generic point, taking the closure and dividing by the generic degree. Now
\[
  P=P\circ{}^tP=\Gamma\circ M\circ{}^t\Gamma,\qquad
  M={}^t\Gamma_f\circ\Gamma_f\in\CH^n(D\times D)_\Q .
\]
The middle correspondence has dimension $n-2c$. Take any representative of its Chow class and alter its components. Writing $g_i,h_i:Z_i\to D$ for the two projections gives
\[
       M=\sum_i d_i(g_i,h_i)_*[Z_i]
         =\sum_i d_i\Gamma_{h_i}\circ{}^t\Gamma_{g_i}.
\]
This includes the rational coefficients and the inverse generic degrees in $d_i$. Thus $P=\sum_i b_i\circ a_i$ with
\[
           a_i={}^t\Gamma_{g_i}\circ{}^t\Gamma\circ P,\qquad
           b_i=d_iP\circ\Gamma\circ\Gamma_{h_i}.
\]
These are of codimension $n-c$ in their respective products, as required. The dimension calculation uses the composed Chow class even when the two graphs meet improperly.
\end{proof}

For a smooth projective surface $S$ use the self-dual decomposition of Murre refined by Kahn, Murre and Pedrini \cite[Propositions~7.2.1 and~7.2.3]{kmp}. Write $\pi$ for the symmetric transcendental projector and $t_2(S)$ for its summand. It realizes
\[
           T=T(S)=\NS(S)^\perp\subset H^2(S)
\]
with divisor twists understood. Here we use rational singular cohomology over $\C$ or geometric $\Q_\ell$-cohomology for $\ell$ invertible. On zero-cycles $\pi$ projects to the Albanese kernel. This assertion persists over algebraically closed extensions, using the base changes of the curve, point and divisor data. In the K3 case one can take
\[
      \pi=\Delta_S-o\times S-S\times o-\sum g^{ij}D_i\times D_j ,
\]
where $o$ has degree one and $(g^{ij})$ inverts the intersection matrix of a rational divisor basis. Put $V=S^2$ and $P=(1-\tau)(\pi\bo\pi)/2$, with composition understood.

\begin{theorem}\label{surface}
Let $S$ satisfy the hypotheses of Theorem~\ref{main}. There is a smooth projective connected surface $Z$ and a split injection of Chow motives
\[
          \bigwedge\nolimits^2 t_2(S) \longrightarrow h^2(Z)\otimes\Lef .
\]
In particular correspondences of codimension three in $V\times Z$ and $Z\times V$ give \eqref{source} in every realization. The projector $P$ is represented on $D_0\times D_0$ for some divisor $D_0\subset V$.
\end{theorem}

\begin{proof}
On point pairs the action of $P$ is alternation of the product of the two projected points. Apply Theorem~\ref{main} over an algebraic closure of the function field of $V$ and use finite descent and norm. Thus $P$ kills the generic point. Chow localization represents it on $D_0\times V$ for some divisor $D_0$. Lemma~\ref{cutlemma} with $(n,c)=(4,1)$ gives the support assertion and a splitting through surfaces $Z_i$.

First restrict the splitting to the middle motives. Denote the two maps by $a,b$ with $ba=1$ on the summand. Let $R$ be the projector on the sum of the degrees $0,1,3,4$ of the $Z_i$, keeping the common twist. This complement is Kimura finite, since it is built from points and degree one of abelian varieties \cite[Proposition~4.2 and \S9]{kaw}. The action of $RabR$ in cohomology is zero for degree reasons. Thus $RabR$ is nilpotent by \cite[Proposition~7.5]{kim}, and so is $bRa$ since $(bRa)^{N+1}=bR(RabR)^N Ra$. Correct the return from the middle motives by the finite geometric series in $bRa$.

To get one connected surface first embed the sum of the $t_2(Z_i)$ into a surface motive. If there is more than one connected component, take a smooth connected complete-intersection surface $Y$ in the product of all components, with hyperplanes from an external very ample bundle. Each projection $p_i$ has positive degree by the multinomial formula. Use the pullbacks and the pushforwards divided by the respective degrees, projecting to $t_2(Z_i)$ at the outer ends. The diagonal composites are the identities. For $i\ne j$ the cross correspondence is a multiple of $(p_i,p_j)_*[Y]$, a sum of products of powers of hyperplane classes by expansion in the Chow ring of the ambient product. Each such product has proper support on at least one side, so the transcendental projections kill it by \cite[Theorem~7.4.3]{kmp}. One can also project to $t_2(Y)$ in the middle. The complementary projector has Kimura finite image and the same nilpotence argument applies since it kills the pullbacks of the transcendental spaces in cohomology by the projection formula. For one component take $Y$ equal to that component. Blow up enough points of $Y$ to accommodate all the algebraic Lefschetz summands of the $h^2(Z_i)$ separately. The blowup formula gives the desired $Z$. In the case of an empty source take $\PP^2$.
\end{proof}

\subsection{Skew-adjoint correspondences}

\begin{corollary}\label{skew}
For any such surface put $D=\operatorname{End}(t_2(S))$ in rational Chow motives, with involution $a\mapsto a^*$ given by transposition. Realization is injective on $D^-=\{a:a^*=-a\}$. The realization kernel $I$ in $D$ is a commutative algebra. If the realized endomorphisms are all self-adjoint then $D$ itself is commutative.
\end{corollary}

\begin{proof}
Identify $D$ with $(\pi\bo\pi)_*\CH^2(S^2)_\Q$ by the graph convention. Then $D^-=P_*\CH^2(S^2)_\Q$ is a summand of $\CH^1(h^2(Z))=\NS(Z)_\Q$ by Theorem~\ref{surface} and \cite[Proposition~7.2.3]{kmp}. Intersection detects these divisor classes. For $a\in I$ the difference $a-a^*$ lies in $I\cap D^-$, so $a$ is self-adjoint. Products in $I$ are also self-adjoint, hence commute in the sense that $ab=(ab)^*=ba$ for $a,b\in I$. The same reasoning works in $D$ under the last hypothesis.
\end{proof}

\begin{proposition}\label{visible}
Suppose $S$ is a K3 surface of Corollary~\ref{k3} over $\overline{\F}_p$. There is a canonical decomposition of its transcendental Chow motive into a summand with faithful endomorphism realization and a summand with zero realization. The endomorphism algebra of the first maps isomorphically onto the full algebra of realized algebraic endomorphisms. There are no morphisms between the two in either direction. Some normalized Frobenius acts as the identity on the second summand.
\end{proposition}

\begin{proof}
Descend the data including $\pi$ to $\F_q$. Let $F$ be the pullback of $q$-power Frobenius divided by $q$ on $t_2(S)$. Frobenius commutes with correspondences of degree zero defined over $\F_q$ in rational Chow motives. In fact the simultaneous pullback of a codimension-two correspondence by the two Frobenius maps multiplies it by $q^2$, by flat pullback under absolute Frobenius over the field of definition. Also the graph and its transpose compose in both orders to $q^2$ times the diagonal, since Frobenius is finite radicial of degree $q^2$. Thus $F^*=F^{-1}$.

Take the characteristic polynomial $f$ of $F$ on $T$. Its coefficients are rational and it has no root of unity by divisor Tate \cite[Theorem~1.5]{iik}. Since $f(F)\in I$ commutes with $F$, the product $(F-F^{-1})f(F)$ is skew-adjoint and realizes zero, so is zero by Corollary~\ref{skew}. We obtain
\[
              (F^2-1) f(F)=0\quad\text{in }D.
\]
Take the Chinese remainder idempotent $e$ equal to one modulo $f$ and zero modulo $x^2-1$, evaluated at $F$. It realizes the identity. For every $n>0$, $F^n-F^{-n}$ is invertible on $e$ by coprimality and is zero on $1-e$. Thus $e$ is a polynomial with zero constant term in $F^n-F^{-n}$, by polynomial inversion on $e$. This description is unchanged on replacing $F$ by any positive power.

Every $a\in D$ is defined over some $\F_{q^n}$ and commutes with $F^n$. Hence $e$ is central. For $a\in I$ the same skew argument gives $(F^n-F^{-n})a=0$, whence $ea=0$. Thus $I=(1-e)D$ and $eD$ maps isomorphically to the realized algebra. This characterizes $1-e$ as the identity of the kernel ideal, independently of the choices. The characteristic polynomial and $e$ work for every invertible coefficient prime. Finally $F^2$ is the identity on $1-e$. This does not assert the vanishing of that summand.
\end{proof}

\section{Constant-cycle curves and Frobenius on Chow groups}\label{purity}

Let $k=\overline{\F}_p$. Huybrechts \cite[Propositions~9.2 and~9.4]{huyccc} relates the constant-cycle question for K3 surfaces over $k$ to the Bloch--Beilinson prediction over a function field, and proves it assuming Kimura finite-dimensionality. For varieties dominated by products of curves see also Schoen \cite{schoen}. We obtain the following implication directly from symmetry.

\begin{theorem}\label{purityth}
Let $S$ be a smooth projective surface over $k$. Suppose \eqref{sym} holds rationally for the Albanese kernel over an algebraic closure of $k(S^2)$. This includes all the surfaces of Theorem~\ref{main}. Then
\begin{enumerate}
\item For every algebraically closed extension $\Omega/k$ of transcendence degree at most one, $A(S_\Omega)=0$ integrally.
\item In particular, for a K3 surface as in Corollary~\ref{k3},
\[
                 \CH_0(S_{\overline{\F_p(t)}})\simeq\Z
\]
by degree. Every integral curve $C\subset S$ is a constant-cycle curve. More precisely, its generic point differs from a fixed point of $S(k)$ by a torsion class over $k(C)$.
\item Let $X$ be any product over $k$ of surfaces as above and smooth projective curves. With the product Chow--K\"unneth projectors one has
\begin{equation}\label{purech}
             \CH^j(X)_\Q=\CH^j(h^{2j}(X))_\Q.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
The proofs of Theorem~\ref{surface} and Corollary~\ref{skew} used only the stated hypothesis over the algebraic closure of the function field. Choose a common finite field $\F_q$ defining the surfaces, curves, points and Chow projectors under consideration. On the transcendental Chow motive of any such surface the skew argument in Proposition~\ref{visible} still gives
\[
                  (F^2-1)f(F)=0
\]
for normalized Frobenius, even if $f$ has roots of unity. Here $f$ is the characteristic polynomial on the realized transcendental space. It has rational coefficients by the Weil conjectures and subtraction of the divisor action. Every complex root of $(x^2-1)f(x)$ has absolute value one. Hence on $t_2$ the unnormalized Frobenius pullback is annihilated in Chow by a polynomial all of whose complex roots have absolute value $q$.

On each other surface summand of degree $i$, or on the degree-$i$ part of a curve, one has an annihilating polynomial with all root moduli $q^{i/2}$. Indeed take the characteristic polynomial in cohomology and raise it to a sufficiently high power by Kimura nilpotence on these summands. Frobenius pullback respects the projectors by the simultaneous pullback calculation, with the dimension in place of two. Tensoring gives the same assertion in total degree $i$ on $X$. This last step is just multiplication in a tensor product of the finite-dimensional polynomial algebras generated by the individual operators. The possible roots multiply, and no squarefreeness is required.

Now any cycle of codimension $j$ over $k$ is defined over some $\F_{q^n}$. Pullback by the corresponding Frobenius power multiplies its class by $q^{nj}$, by flat pullback of cycles on a smooth variety over the field of definition. On a summand of degree $i\ne2j$ the annihilating polynomial for that power is coprime to $x-q^{nj}$. This proves \eqref{purech}.

To see the first assertion spread a projected zero-cycle over $k(C)$, for any smooth projective curve $C$, to a codimension-two cycle on $C\times S$, and apply $\pi$ in the $S$ variable. By \eqref{purech} only $h^2(C)\otimes t_2(S)$ can contribute. The degree-two projector on $C$ has image supported at a point of $C$ and restricts to zero at its generic point. This proves vanishing of the projected class. Over $k$ itself use \eqref{purech} on $S$. Over $\Omega$ every element of the rational Albanese kernel is in the image of $\pi$ and the finite data for a cycle descend to $k$ or to such a curve function field. Thus the kernel is torsion integrally. Rojtman and Milne \cite{roj,milzero} kill this torsion. A K3 has trivial Albanese, and applying the same generic-point argument to the normalization of an integral curve gives the stated constant-cycle assertion, also at $p=2$.
\end{proof}

For these products \eqref{purech} also forces compatibility of the Chow--K\"unneth decomposition with multiplication. Indeed the small diagonal in $X^3$ has total degree $4\dim X$ by \eqref{purech}, and the projectors are self-dual. This purity leaves open the cycle map on the middle components themselves.

\begin{corollary}\label{function}
For $X,Y$ products as in Theorem~\ref{purityth}, pullback gives an isomorphism
\[
       \CH^j(h^{2j}(X))_\Q \longrightarrow
                 \CH^j(h^{2j}(X)_{k(Y)})_\Q .
\]
If $S,S_1,\ldots,S_n$ are K3 surfaces as in Corollary~\ref{k3} over $k$, one has
\[
  \CH_0(S_{k(S_1\times\cdots\times S_n)})_\Q
  \simeq \Q\oplus\bigoplus_{i=1}^n
                   \operatorname{Hom}(t_2(S_i),t_2(S)).
\]
\end{corollary}

\begin{proof}
Spread a class in the first assertion over $Y\times X$ and apply the indicated projector on $X$. Only $h^0(Y)$ can contribute by \eqref{purech}, so it comes from $X$. Injectivity follows by specializing a rational equivalence at a closed point of a suitable open of $Y$.

For the second assertion spread a zero-cycle similarly. The degree-four projector on $S$ gives the constant degree class. A target degree zero or algebraic degree two is zero on zero-cycles. The target $t_2(S)$ requires exactly one degree-two source by \eqref{purech}. In that slot the algebraic projector has proper source support and vanishes at the generic point. The contributions are therefore evaluations of the displayed homomorphisms. For injectivity specialize all but one source at general constant points. The corresponding degree-zero constant contributions vanish by Theorem~\ref{purityth}. In the remaining slot a correspondence vanishing generically is supported over a proper closed subset by localization and hence vanishes between transcendental projectors by \cite[Theorem~7.4.3]{kmp}.
\end{proof}

\subsection{The summand with zero realization}

\begin{proposition}\label{removed}
Let $S$ be as in Proposition~\ref{visible}. If a finite-order automorphism $g$ of $S$ acts on $H^0(S,\omega_S)$ with order greater than two, the summand with zero realization is zero. If in addition the stable multiplicity on nonzero $T$ is at least two, endomorphism realization of $t_2(S)$ remains faithful after arbitrary algebraically closed extension of $k$.
\end{proposition}

\begin{proof}
Take a $g$-invariant rational point class by averaging. Then $g$ acts on the transcendental motive with $g^*=g^{-1}$, writing $g$ for the induced automorphism. For the central kernel idempotent $P_0=1-e$ of Proposition~\ref{visible}, $gP_0$ is self-adjoint. Thus $g^2P_0=P_0$.

Let $Y$ be a smooth projective model of the quotient by $\langle g^2\rangle$. On the transcendental motive the group average factors through $h(Y)$. Indeed the graph of the rational quotient and its transpose give the sum of group graphs over the torsor open. The discrepancy is killed between transcendental projectors by \cite[Theorem~7.4.3]{kmp}. The quotient is separable, so pluricanonical forms on $Y$ pull back injectively to a resolution of the source and hence to $S$. Therefore $\kappa(Y)\le0$ and $p_g(Y)=0$, the latter by the two-form action. Kawabe \cite[Theorem~11.3]{kaw} gives Kimura finite-dimensionality of $h(Y)$. The identity of the summand for $P_0$ is both homologically zero and a retract of this motive's identity, so nilpotence forces $P_0=0$.

Over any algebraically closed extension the skew injection still holds by Theorem~\ref{main}. For $a$ in the extended realization kernel and $r,s$ arbitrary endomorphisms we have $ra=ar^*$ by self-adjointness, and comparison of $(rs)a$ with $r(sa)$ gives $[r,s]a=0$. Extend coefficients to split the endomorphism algebra from the ground field. Choose a finite field of definition over which distinct Frobenius eigenvalues stay distinct under powering. Semisimplicity then makes the centralizer unchanged under all further extensions. Each geometric correspondence descends to some such extension. By Proposition~\ref{visible} and \cite[Propositions~2.4 and~2.7, equation~(2.2)]{iiks}, the split algebra is a product of matrix algebras, each of size at least two. Every off-diagonal matrix unit is a commutator. Thus all of them kill $a$ by left multiplication, and their products include every diagonal matrix unit. This gives $a=0$.
\end{proof}

\section{Exterior powers and Frobenius relations}\label{arith}

Write $d=\dim T$, $U=(\bigwedge^2T)(1)$ and $k=2s+\epsilon$ with $\epsilon\in\{0,1\}$. Grouping into pairs and projecting by total alternation gives a split inclusion
\begin{equation}\label{exterior}
        (\bigwedge\nolimits^k T)(s)
           \longrightarrow\Sym^s U\otimes T^{\otimes\epsilon}.
\end{equation}
Indeed the alternating projector is a subprojector of the product of the pair alternators, and interchanging two complete pairs is even. Already in Chow motives the same grouping works with $t_2$ in place of $T$, using Theorem~\ref{surface} on each pair. Theorem~\ref{surface} gives a source of dimension $2(s+\epsilon)$ and geometric coniveau at least $s$ on $\bigwedge^k T$. Here a source shifted by $s$ gives coniveau $s$ by the dimension of the projection of the supporting correspondence to $S^k$.

\begin{corollary}\label{compl}
For a K3 surface of Corollary~\ref{k3} over the algebraic closure of a finite field, the geometric coniveau of $\bigwedge^k T$ in $H^{2k}(S^k)$ is at least
\[
             \max\{\lfloor k/2\rfloor,\ k-\lceil(d-k)/2\rceil\}
             \qquad(0\le k\le d).
\]
Write $W$ for the summand with faithful endomorphism realization in Proposition~\ref{visible}. If a stable Frobenius label on $T$ has multiplicity at least two, $W^{\otimes2}$ is a Chow summand of copies of $h^2(Z)\otimes\Lef$. In particular, over any algebraically closed extension any two zero-cycles on $S$ in the image of the projector for $W$ have zero exterior product with rational coefficients.
\end{corollary}

\begin{proof}
Pass to a finite field of definition and extend it so the distinct eigenvalues on $T(1)$ remain distinct under powering. Use semisimplicity and the K3 square theorem of Ito, Ito and Koshikawa \cite[Theorem~1.5]{iik}. Over splitting coefficients every tensor of two opposite eigenspaces is algebraic, and every matrix unit within an eigenspace is an algebraic endomorphism. The labels occur in inverse pairs and none is a root of unity. A basis volume in $\bigwedge^dT$ with its twist is therefore algebraic by pairing opposite bases and alternating. The dual volume is algebraic as well. Contraction gives an algebraic isomorphism
\[
         \bigwedge\nolimits^kT\simeq
             (\bigwedge\nolimits^{d-k}T)(d-2k).
\]
Apply \eqref{exterior} in the complementary degree. Extension of the coefficient field does not change the coniveau inclusion.

In the nonempty case the multiplicity is common to all labels \cite[Proposition~2.4]{iiks}. In the endomorphism algebra of $W$ we have actual matrix units after extending the coefficient field. Indeed the full centralizer algebra on $T$ over $\Q_\ell$ is supplied by the square theorem, with the scalar extension assertion of \cite[Corollary~2.2 and Proposition~2.7, equation~(2.2)]{iiks}. The same centralizer works over all further extensions by separation of the labels. Proposition~\ref{visible} lifts the multiplication table. Split this finite-dimensional rational algebra over a number field. Decompose $W$ by diagonal matrix units. For two different summands the tensor in the indicated order is a retract of the alternating square, by projecting back to that order and multiplying by two. For two equal summands use a matrix unit to replace the second by a distinct isomorphic summand, then undo it on return. This proves the splitting after scalar extension by Theorem~\ref{surface}. It descends with extra copies by expanding both maps in a rational basis of the coefficient field and applying a rational linear functional taking one to one to their composite. The zero-cycle assertion follows since correspondences of codimension three from the fourfold to a surface kill zero-cycles.
\end{proof}

We apply the splitting to the rational Tate conjecture. We recall the relation formalism of Li \cite[Theorem~3.2]{li} and \cite[Proposition~19]{long}. Compare Baker \cite[Theorem~4.67]{baker} for a single K3 surface and Pineda Montoya \cite[Theorem~3.10]{spm} for the mixed tests when each block satisfies full Tate. The additional step here replaces suitable pairs of letters in a word by one surface factor each. For a finite list of K3 surfaces over a finite field, pass to a common extension defining the chosen divisor bases and killing the torsion of the multiplicative group generated by the normalized transcendental labels. Take a letter for each distinct label up to inversion \emph{within each surface}, retaining separate letters across surfaces. Write
\[
   \Gamma=\ker\left(\Z^{I}\longrightarrow\overline{\Q}^{\,*},
                \quad (n_j)\longmapsto\prod_j \alpha_j^{n_j}\right).
\]
A negative coefficient uses inverse letters. Over splitting coefficients a word represents the full ordered tensor block of its labels, including their multiplicities. We call a block algebraic if it is spanned by cycle classes after scalar extension. A word for $n\in\Gamma$ uses $|n_j|$ letters of the indicated sign on each coordinate. Divisors and top and bottom cohomology are handled separately.

\begin{proposition}\label{test}
Fix a finite integral generating list for $\Gamma$ containing the negatives of its members. For one generator let $n_i$ denote the number of letters on the $i$-th surface and let $M_i$ be the maximum repetition of any of its labels, taking zero for an empty word. Put
\[
 r_i=
 \begin{cases}
 n_i &\text{without a genus-one pencil},\\
 \lceil n_i/2\rceil &\text{with a pencil and multiplicity at least two},\\
 \max\{\lceil n_i/2\rceil,M_i\}&\text{with a pencil and multiplicity one}.
 \end{cases}
\]
After finite extension there is one smooth projective geometrically connected surface $Y$ such that algebraicity of the block of this generator is equivalent to algebraicity of finitely many specified subspaces in middle degree on $Y^{\sum r_i}$. The same $Y$ works for all generators. Thus the middle Tate conjecture on $Y^r$, for $r$ the largest of these sums, suffices for all mixed powers of the list. The empty list of generators requires no test.
\end{proposition}

\begin{proof}
In the last row one can form $\min(\lfloor n_i/2\rfloor,n_i-M_i)$ disjoint pairs of different labels. When one label occurs more than half the time pair every other entry with it. Otherwise order in contiguous equal blocks and pair the first $\lfloor n_i/2\rfloor$ slots with the last $\lfloor n_i/2\rfloor$ in order. In either case each pair can be sent to the alternating square and recovered by the ordered eigenspace projections. These projections are polynomials in Frobenius on the given summand. Corollary~\ref{compl} handles the repeated-label pairs in the second row. Each pair now costs one surface and one Tate shift by \eqref{source}. Each remaining letter costs one surface. The forward maps and return maps are algebraic, so the images after projection to the required summands are equivalent tests. The degree in the new product is twice its number of factors with the corresponding middle twist.

To combine all the surfaces, list the original surfaces and each connected auxiliary component, extending the field for the finite data. If there is more than one surface, take a smooth geometrically connected complete-intersection surface $Y$ in their product over the algebraic closure, using powers of an external very ample line bundle, and descend it to a finite extension. Each projection $p_i$ is generically finite of positive degree. Indeed the intersection of the complete-intersection class with the pullback of a point is positive by the multinomial formula. Thus $(p_i)_*p_i^*=\deg p_i$ on each factor. Apply these maps slot by slot, using separate projections for each prescribed summand of a direct sum. No disjointness of their images is necessary. Pad shorter tests by exterior products with an ample class, recovering the original by contraction.

We included both signs of every generator. Addition uses exterior products and contraction of opposite slots. Arbitrary tensors in the remaining slots are obtained by choosing dual vectors in each cancelled pair. Insertions of arbitrary opposite pairs on each individual surface are supplied by the K3 square theorem. Thus once both signs of a generating list are algebraic, so is every block. Semisimplicity identifies these blocks with the entire invariant space on every mixed power, up to the already algebraic pieces.

All constructions can first be checked at a single invertible coefficient prime. For each original product choose rational cycles on complementary invariant spaces with nonsingular intersection matrix of the required size. Such choices exist by semisimplicity, and the entries are rational intersection numbers. Comparison of Frobenius polynomials \cite{km} gives the same upper bound at the other primes and for rational crystalline Frobenius, so the same cycles suffice. Averaging cycles over finite extensions gives the assertion over each field of definition. Torsion was killed for the entire original label group, hence one initial extension works for arbitrarily long words.
\end{proof}

\begin{corollary}\label{fifth}
For a single finite-field K3 with a geometric genus-one pencil and $m$ stable inverse pairs, the preceding sufficient exponent can be taken at most $\lceil m/2\rceil\le5$. For relation rank at least two one may take three. If the relation lattice is zero no additional test is required.
\end{corollary}

\begin{proof}
For a supersingular surface the transcendental space is zero. Use the necessary direction of Li's classification \cite[Theorem~11.4 and Appendix~C]{li}. On its list of nonzero lattices, one has integral bases with entries in $\{0,1,-1\}$, lengths at most $m$, and lengths at most six at rank at least two. We recall how to see the bounds.

For block constants use indicators, and for a zero-sum condition use their differences. Use anchored rectangles for the zero-margin grid, adding a permutation matrix for equal margins. Stars and triangles give the oriented cuts and cycles. For the signed polygons of \cite[Lemma~11.1]{li}, use the all-ones potential and twice all but one of the unit potentials. For the unoriented edges on five vertices, $D_4$ uses pair sums of zero-sum potentials $e_i-e_5$. For the kernel of unsigned incidence, number the vertices $0,\ldots,4$. Prescribe one on one of $13,14,23,24,34$, minus one on $12$ (on $13$ for the choice $34$), and zero on the other edges away from $0$. Complete by the unique star at $0$ making the margins zero. These form a basis since the six entries away from $0$ have only the zero-sum constraint, and the five differences are a tree basis. Each has length four. To obtain $D_6$ add a pentagon, since the common margin is even. The accompanying program \texttt{lattices.py} verifies membership, rank and saturation for these 74 rows on the 26 nonzero models.
The geometric Picard number is positive and even by the inverse-pair description, so $m\le10$. Apply Proposition~\ref{test}.
\end{proof}

For example, a ten-letter determinant on a single surface with ten distinct labels goes to five surface factors. This does not express the class as a product of five algebraic pairs. In degree three the remaining question already concerns a projected class on $Z\times S$. The alternating Chow identity supplies one shift. A second shift would require a further geometric argument.

\paragraph{Research disclosure.}
The contributor directed the research and selected the results for submission. OpenAI Codex (GPT-6) generated most of the text and developed the arguments and computations. Separate AI agents reviewed the proof and proposed corrections. No human checking or understanding of any part is claimed. The programs check the pencil identities, pairings and integral bases. They do not verify the geometry or the classification of possible Frobenius actions.

\end{document}